\documentclass[11pt,a4paper]{article}
\usepackage[margin=26mm,top=27mm,bottom=25mm,headheight=15pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,xcolor,fancyhdr}
\usepackage[hidelinks]{hyperref}
\definecolor{ink}{HTML}{183249}
\definecolor{accent}{HTML}{146C73}
\hypersetup{pdftitle={The quantum chromatic number of Lalonde's graph joins},pdfauthor={Daniel Cahill},colorlinks=true,linkcolor=accent,urlcolor=accent,citecolor=accent}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newcommand{\C}{\mathbb C}
\newcommand{\iq}{\mathrm i}
\newcommand{\rank}{\operatorname{rank}}

\newcommand{\qchi}{\chi_{\mathrm q}}
\title{\vspace{-9mm}\color{ink}\bfseries The quantum chromatic number of\par Lalonde's graph joins\par\medskip\large The arbitrary-rank case}
\author{Daniel Cahill\\\small Independent researcher\\[-1pt]
\footnotesize\href{https://daniel-cahill.drakokorian.chatgpt.site/}{Research portfolio}\quad\textbar\quad
\href{https://orcid.org/0009-0009-0829-9389}{ORCID 0009-0009-0829-9389}}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We prove that the quantum chromatic number of $G_{19}\vee K_{n-3}$ is $n+1$ for every $n\geq 3$, answering a conjecture of Lalonde for unrestricted finite-dimensional perfect quantum colourings. The key step is an all-rank rigidity lemma for four real leaf spaces: a common cross-Gram kernel and a four-versus-three dimension count force every coordinate map to be invertible. The remaining six vertices determine a rotation-invariant linear relation, not assumed to be the graph of an operator. Its two complex sign sectors give mutually orthogonal same-sign subspaces across colours, yielding the contradiction $3nr\leq 2nr$. A complete Lean~4 formalization checks the graph, arbitrary-rank projection model, and unbounded theorem.
\end{abstract}

\section{Statement and graph}
We consider the graph $G_{19}$ from Lalonde~\cite[\S1.2, Figure~1, and \S4.2]{lalonde}. The following list gives its vertices as mutually nonzero vectors in $\C^3$; adjacency is Hermitian orthogonality. Indices start at 1:
\[
\begin{array}{c|l}
1\text{--}3 &(1,0,0),(0,1,0),(0,0,1)\\
4\text{--}9 &(1,1,0),(1,-1,0),(1,0,1),(1,0,-1),(0,1,1),(0,1,-1)\\
10\text{--}13 &(1,1,1),(1,1,-1),(1,-1,1),(1,-1,-1)\\
14\text{--}16 &(1,0,-\iq),(0,1,-\iq),(1,\iq,0)\\
17\text{--}19 &(1,1,\iq),(1,-\iq,\iq),(1,-\iq,1).
\end{array}
\]
Its graph6 name is \texttt{RxLAKA@AgYAWDGO?O?@??A?W@@OC@\_}. The join $G_{19}\vee K_{n-3}$ adds $n-3$ mutually adjacent vertices, each adjacent to every original vertex. For a finite graph $G$, the quantum chromatic number $\qchi(G)$ is the least $k$ for which a perfect finite-dimensional quantum $k$-colouring exists. We use its equivalent projective formulation~\cite{cameron,lalonde}: on a nonzero finite-dimensional complex Hilbert space, each vertex has $k$ orthogonal projections summing to the identity, and adjacent vertices' projections at any common colour have orthogonal ranges. There are no assumptions on ranks or on commutation of different vertices' projections.

\begin{theorem}\label{thm:main}
For every integer $n\geq3$,
\[
\boxed{\qchi(G_{19}\vee K_{n-3})=n+1.}
\]
\end{theorem}
A proper ordinary 4-colouring of $G_{19}$ is the vector
\[
(1,2,3,2,1,3,1,3,2,3,2,4,1,1,2,1,3,2,3).
\]
The 36 edges and all 171 unordered distinct vertex pairs can be checked by Gaussian-integer dot products; they agree with the graph6 encoding. Giving the new clique distinct additional colours proves the upper bound. We now rule out an $n$-colouring; fewer colours can be padded by zero projection outcomes.

\section{Rank symmetrization and the real subsystem}
Suppose an $n$-colouring is represented by projections on a space of dimension $d\geq1$. Take the direct sum of $n$ copies, in the $j$th shifting every colour cyclically by $j$. For any vertex and any colour, the ranks in the blocks run over all the original outcome ranks, so the resulting rank is $r=d$. The new space has dimension $nr$, and all the projection relations persist. Thus in what follows each vertex--colour range has dimension $r>0$.

Fix a colour. The ranges at the $n-3$ new vertices form an orthogonal direct sum of dimension $(n-3)r$. All original ranges lie in its $3r$-dimensional orthogonal complement. Denote these original ranges by $E_1,\ldots,E_{19}$. The triangle $123$ gives an orthogonal decomposition into $r$-dimensional spaces $A\oplus B\oplus C$. The triangles $345$, $267$, and $189$ likewise imply that $X_+=E_4,X_-=E_5$ decompose $A\oplus B$, $Y_+=E_6,Y_-=E_7$ decompose $A\oplus C$, and $Z_+=E_8,Z_-=E_9$ decompose $B\oplus C$, always orthogonally.

\begin{lemma}[Arbitrary-rank real rigidity]\label{lem:rigid}
There is a common unitary gauge identifying $A\oplus B\oplus C$ with $K^3$, where $\dim K=r$, in which the first 13 ranges are the tensor lifts of the first 13 listed vectors: in particular, the four leaf ranges are $\{(x,sx,tx):x\in K\}$ for $s,t\in\{1,-1\}$.
\end{lemma}
\begin{proof}
Index $E_{10},\ldots,E_{13}$ by $j=(s_j,t_j)=(+,+),(+,-),(-,+),(-,-)$. For a vector $(x,y,z)$ in the leaf $j$, the adjacency relations imply
\begin{equation}\label{eq:pairs}
(x,y)\in X_{s_j},\qquad (x,z)\in Y_{t_j},\qquad (y,z)\in Z_{s_jt_j}.
\end{equation}
Choose separate $r$-dimensional spaces $D_j$ and isometries $T_j:D_j\to E_j$. Write $T_j=(a_j,b_j,c_j)$ and set $B_j=s_jb_j$, $C_j=t_jc_j$. For distinct leaves $j,k$, the orthogonal pair decompositions in \eqref{eq:pairs} give
\begin{equation}\label{eq:grams}
a_k^*a_j=B_k^*B_j=C_k^*C_j.
\end{equation}
For example, if $s_j\neq s_k$, the $X$ pair gives $a_k^*a_j=-b_k^*b_j$. If the $s$ signs agree, the $t$ and $st$ signs differ, and the $Y,Z$ pairs imply $a_k^*a_j=b_k^*b_j$. The same reasoning with $t$ gives the other equality.

Define the common kernel
\[
D_j^0=\bigcap_{k\neq j}\ker(a_k^*a_j),\qquad d_j=\dim D_j^0.
\]
By \eqref{eq:grams} it is also the corresponding kernel for each of the $B,C$ families. For any one of the three coordinate families $L=(L_j)_j$, with $L_j=a_j,B_j,$ or $C_j$, let $U_L=\bigoplus_j L_j(D_j^0)$, an orthogonal direct sum. The reason is that $L_j(D_j^0)$ is orthogonal to the entire image $L_k(D_k)$ whenever $k\neq j$. Hence $u_L=\dim U_L=\sum_j\dim L_j(D_j^0)\leq r$.

Let $\pi_L$ be the orthogonal projection onto $U_L^\perp$ in its coordinate space. We claim that $\ker(\pi_LL_j)=D_j^0$. One inclusion follows from the construction. Conversely, if $L_jx\in U_L$, then it is orthogonal to $L_k(D_k^0)$ for $k\neq j$. It therefore lies in $L_j(D_j^0)$: write $L_jx=L_jy$ for some $y\in D_j^0$. Now $\ker L_j\subseteq D_j^0$ by definition, so $x-y\in D_j^0$ and $x\in D_j^0$. Rank-nullity gives
\[
r-d_j=\rank(\pi_LL_j)\leq r-u_L,\qquad d_j\geq u_L.
\]
The joint map $x\mapsto(a_jx,B_jx,C_jx)$ is injective because it is a sign modification of $T_j$. Restricting it to $D_j^0$ yields
\[
d_j\leq \dim a_j(D_j^0)+\dim B_j(D_j^0)+\dim C_j(D_j^0).
\]
Set $M=\max(u_a,u_B,u_C)$. Summing over the four leaves gives the decisive inequality
\[
4M\leq\sum_jd_j\leq u_a+u_B+u_C\leq3M.
\]
Consequently all $u_L$ and $d_j$ vanish. Each of the coordinate maps has kernel zero, hence is invertible between equal-dimensional spaces.

Put $R_j=B_ja_j^{-1}$ and $S_j=C_ja_j^{-1}$. Equation~\eqref{eq:grams} implies $R_k^*R_j=I$ and $S_k^*S_j=I$ for distinct $j,k$. Fix $k$; all three other $R_j$ must equal $(R_k^*)^{-1}$. Comparing two such indices gives $R^*R=I$ for their common value $R$, and then $R_k=R$. Similarly there is a common unitary $S$. Use $R^*$ to identify $B$ with $A$ and $S^*$ to identify $C$ with $A$. In this gauge the leaves are exactly $(x,sx,tx)$ as claimed. Each pair projection is a whole $r$-dimensional graph contained in the corresponding $r$-dimensional pair range in \eqref{eq:pairs}, so those ranges are precisely the expected real pair graphs.
\end{proof}

\section{An invariant relation from six complex vertices}
Work in the gauge $K^3$ of Lemma~\ref{lem:rigid}. Vertex 14 is in the $AC$ coordinate plane; let $R\subseteq K\oplus K$ denote its orthogonal complement in that plane, so $\dim R=r$. Vertex 15 lies in the $BC$ plane, and vertex 16 in the $AB$ plane. In this section orthogonal complements of those ranges refer only to their respective two-coordinate planes.

Vertex 17 is orthogonal to vertex 5, whose range is $(x,-x,0)$, so its vectors are of the form $(u,u,w)$. The $AC$ projection is injective and lies in $R$ by adjacency to 14. Equality of dimensions makes this projection onto $R$. Precisely the same pair is the $BC$ projection; adjacency to 15 and the dimension equality show that the complement of 15 is also $R$. We obtain
\begin{equation}\label{eq:E17}
 E_{17}=\{(u,u,w):(u,w)\in R\}.
\end{equation}
Vertex 18, adjacent to 8,14,16, has vectors $(u,v,-v)$; its $AC$ projection is injective and onto $R$. Its $AB$ projection is also injective and spans the complement of 16, which therefore is $DR$ for $D(u,w)=(u,-w)$. Thus
\begin{equation}\label{eq:E18}
 E_{18}=\{(u,-w,w):(u,w)\in R\}.
\end{equation}
Vertex 19, adjacent to 7,15,16, has vectors $(u,v,u)$. Its $BC$ projection is injective and onto $R$; the $AB$ projection is injective and spans the complement of 16, which is consequently $S_0R$ for $S_0(u,w)=(w,u)$. Hence
\begin{equation}\label{eq:E19}
 E_{19}=\{(w,u,w):(u,w)\in R\},\qquad DR=S_0R.
\end{equation}
It follows that $R=JR$ for $J=DS_0$, the complex-linear map $J(u,w)=(w,-u)$.

Since $J^2=-I$, its two spectral subspaces are the graphs $(u,\iq b u)$ for $b=\pm1$. The spectral projections $(I-\iq bJ)/2$ preserve $R$. Define $K_b=\{u:(u,\iq b u)\in R\}$. The direct-sum decomposition of $R$ into the two eigen-graphs gives
\begin{equation}\label{eq:signs}
\dim K_++\dim K_-=r.
\end{equation}
This does not require the two subspaces $K_+,K_-$ of $K$ to be disjoint or orthogonal: the direct sum is in $R\subseteq K\oplus K$. In particular no graph or invertibility hypothesis was imposed on the relation $R$.

For every $x\in K_b$, equations~\eqref{eq:E17}--\eqref{eq:E19} yield the three vectors
\begin{equation}\label{eq:three}
(x,x,\iq b x)\in E_{17},\qquad (x,-\iq b x,\iq b x)\in E_{18},\qquad (x,-\iq b x,x)\in E_{19}.
\end{equation}
For the last membership use the vector $(\iq b x,x,\iq b x)$ and multiply by $-\iq b$.

\section{Same-sign orthogonality across colours}
We restore the colour index $a$. Let $W_a:K_a^3\to H$ be the isometric embedding of its normalized restriction from the preceding sections, and write $K_{a,b}$ for its sign subspaces. No assertion is made that the images of $W_a$ and $W_d$ are orthogonal. For distinct colours $a,d$, write the $3\times3$ operator blocks of $W_a^*W_d$ as $M_{ij}:K_d\to K_a$. The within-vertex orthogonality at vertices 1,2,3 gives $M_{ii}=0$. At vertices 4,6,8, the positive pair graph descriptions give $M_{ij}+M_{ji}=0$ for $i\ne j$. These are transpose-skew block identities, not adjoint identities.

Fix a sign $b$, and take arbitrary $x\in K_{a,b},y\in K_{d,b}$. Write $m_{ij}=\langle x,M_{ij}y\rangle$ for $i<j$. Using the convention of conjugate-linearity in the first entry, for any scalar vector $v\in\C^3$,
\begin{equation}\label{eq:weighted}
\langle W_a(v\otimes x),W_d(v\otimes y)\rangle
=\sum_{i<j}(\overline v_i v_j-\overline v_jv_i)m_{ij}.
\end{equation}
Apply \eqref{eq:weighted} at the three vertices in \eqref{eq:three}, using within-vertex orthogonality for colours $a,d$. Division by $2\iq b\neq0$ gives, respectively,
\[
 m_{13}+m_{23}=0,\qquad -m_{12}+m_{13}=0,\qquad -m_{12}+m_{23}=0.
\]
Thus all three entries vanish. Since $x,y$ were arbitrary, every block pairing between the same-sign coordinate spaces vanishes, including the reversed and diagonal pairings. Therefore the subspaces
\[
 L_{a,b}=W_a(K_{a,b}\oplus K_{a,b}\oplus K_{a,b})
\]
are pairwise orthogonal as $a$ varies for each fixed $b$. Each has dimension $3\dim K_{a,b}$. Hence, for each sign, $3\sum_a\dim K_{a,b}\leq nr$. Adding the two inequalities and applying \eqref{eq:signs} separately for every colour gives $3nr\leq2nr$, impossible for $r>0$. This excludes all $n$-colourings, and padding eliminates colourings with fewer colours. The ordinary upper bound completes the proof of Theorem~\ref{thm:main}.\hfill$\square$

\section{Scope, prior results and machine verification}
Lalonde's Theorems 4.3 and 4.5 and Lemma 4.6 treat rank one, with a related skew-block calculation in Proposition 5.1; the text immediately after Lemma 4.6 identifies the missing arbitrary-rank nondegeneracy and representation structure. Our real-subsystem step uses equality of signed off-diagonal cross-Grams and a four-versus-three common-kernel count, and the complex-subsystem step uses an invariant relation rather than a scalar sign classification. These close the arbitrary-rank obstruction while retaining the earlier rank-one result and its general strategy. Equal-rank reduction is standard~\cite{cameron,lalonde}; the four-leaf dimension contradiction in the special quantum-three-colour setting of the real graph already appears in Man\v{c}inska and Roberson~\cite[\S4, Lemmas 2--5 and Theorem 1]{mr}. We do not claim new generic orthogonal packing or a theorem for every graph join. Eriksson's related~\cite{eriksson} rank-one $G_{16}$ join result and unrestricted specific $G_{32}$ result concern different graphs. Our theorem concerns finite-dimensional exact perfect strategies only, not approximate or commuting-operator colourings.

\newpage
\subsection*{Reproduction}
The companion source implements the complete argument in Lean~4.19.0 with Mathlib pinned to generation 
\begin{center}\small\texttt{c44e0c8ee63ca166450922a373c7409c5d26b00b}\end{center} The root statements
\begin{quote}\small\texttt{Lalonde.lalonde\_G19\_original}\\
\texttt{Lalonde.lalonde\_G19\_least}\end{quote}
respectively give the upper bound and the impossibility of every $k\leq n$, and identify the least feasible quantum colour number. The literal model uses arbitrary finite-dimensional projective measurements, symmetrized cyclically, with no rank-one assumption. Graph6 adjacency, vector adjacency and the ordinary colour vector are kernel-checked finite statements; the rank and sign arguments are general theorems, not a finite dimension enumeration. The source-only project contains the dependency pins and reproduction instructions. The final theorem's axiom audit reports only the standard axioms \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}.

\paragraph{Disclosure.} This independent research was directed by Daniel Cahill. AI tools assisted in literature review, proof discovery, Lean development and manuscript preparation. The mathematical claims are accompanied by their explicit proofs and reproducible kernel-checkable source.

\end{document}